\documentclass[11pt]{article}
\usepackage[margin=28mm,top=26mm,bottom=28mm,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,tikz}
\usepackage{xcolor}
\usepackage[unicode,hidelinks,hyperfootnotes=false]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]
{Corollary}
\newtheorem{claim}{Claim}
\newtheorem{conjecture}{Conjecture}
\newcommand{\LL}{\mathcal L}
\title{Cycle lengths through prescribed edges of longest cycles}
\author{Xia Wang\thanks{School of Mathematics, Shandong University, Jinan, China; Extremal Combinatorics and Probability Group (ECOPRO),
Institute for Basic Science (IBS), Daejeon, South Korea.
Supported by IBS-R029-C4 and the China Scholarship Council.
Email: \texttt{xiawang@mail.sdu.edu.cn}.}
\and Xiaolin Wang\thanks{School of Mathematics and Statistics,
Fuzhou University, Fuzhou 350108, P.R. China. Supported by NSFC 12401447.
Email: \texttt{xiaolinw92@163.com}.}
\and Xin Wei\thanks{Extremal Combinatorics and Probability Group (ECOPRO),
Institute for Basic Science (IBS), Daejeon, South Korea.
Supported by IBS-R029-C4.
Email: \texttt{weixinma@ibs.re.kr}.}}
\date{}
\begin{document}
\maketitle
\vspace{-1.2em}

\begin{abstract}
In 1999, Jacobson and Lehel conjectured that, for each fixed
$k\ge3$, every $k$-regular Hamiltonian graph on $n$ vertices
has $\Omega(n)$ distinct cycle lengths.
In 2016, Verstra\"{e}te proposed a more general conjecture
that every graph of minimum degree at least three and
circumference $t$ has $\Omega(t)$ distinct cycle lengths.
In 2022, Buci\'{c}, Gishboliner and Sudakov established
a lower bound of $n^{1-o(1)}$ in the Hamiltonian case
and proposed a two-part conjecture on the distribution of cycle lengths.

We prove the conjecture of Jacobson and Lehel and the Hamiltonian
case of Verstra\"{e}te's conjecture. Our result also implies both
parts of Conjecture~5.1 of Buci\'{c}, Gishboliner and Sudakov.
Specifically, we prove that there is an
absolute constant $\alpha>0$ such that, for every
Hamiltonian graph $G$ with $K$ vertices of degree at
least three, every edge of any Hamilton cycle of $G$
lies on cycles of at least $1+\alpha K$ distinct lengths.
Moreover, for every fixed $0<\varepsilon<1/2$, every
edge of any Hamilton cycle $C$ in an $n$-vertex graph
of minimum degree at least three can be extended along
$C$ to a path of length at least $(1/2-\varepsilon)n$
that is contained in cycles of $\Omega_\varepsilon(n)$
distinct lengths. The coefficient $1/2$ is asymptotically
best possible.

We disprove Verstra\"{e}te's conjecture in general and obtain
a sharp circumference condition for $2$-connected graphs.
For every fixed $0<\varepsilon\le1$, we show that
if a $2$-connected $n$-vertex graph of minimum degree
at least three has circumference $t\ge\varepsilon n$,
then every edge of any longest cycle lies on cycles
of $\Omega_\varepsilon(t)$ distinct lengths.
Conversely, for every function $f(t)\to\infty$,
we construct a sequence of $2$-connected cubic graphs
with circumference $t\to\infty$, at most $tf(t)$ vertices,
and only $o(t)$ distinct cycle lengths.
\end{abstract}

\section{Introduction}

Throughout this paper, graphs are finite, simple and undirected.
One of the central problems in graph theory is to find cycles
under various structural conditions (see, e.g., the surveys
\cite{Gould,V}).
A particularly well-studied case is the existence of a Hamilton
cycle, a cycle that visits every vertex.
In 1952, Dirac~\cite{Dirac} proved that an $n$-vertex graph with
$n\ge3$ and minimum degree at least $n/2$ is Hamiltonian.
Ore~\cite{Ore} subsequently showed that it suffices to require
the sum of the degrees of any two nonadjacent vertices to be
at least  $n$. Since then, many other sufficient conditions for Hamiltonicity
have been obtained; see, for example,
\cite{Chvatal,CE,BC,Fan,KrS,DMCPS}.

In 1973, Bondy~\cite{BondyMeta} proposed his celebrated
meta-conjecture, which states that almost every nontrivial sufficient
condition for Hamiltonicity also implies pancyclicity, apart from
certain exceptional graphs.
An $n$-vertex graph is \emph{pancyclic} if it contains a cycle
of each length from $3$ to $n$.
A classical example is due to Bondy~\cite{Bondy1} himself, who
proved in 1971 that a Hamiltonian graph with at least $n^2/4$
edges is pancyclic unless it is the complete bipartite graph
$K_{n/2,n/2}$.
In particular, the degree conditions of Dirac \cite{Dirac} and Ore \cite{Ore} also
imply pancyclicity apart from this exception.

An important line of research in this direction concerns
the relation between the vertex-connectivity $\kappa(G)$
and independence number $\alpha(G)$ of a graph.
In 1972, Chv\'{a}tal and Erd\H{o}s~\cite{CE} proved that
every graph $G$ of order at least three with
$\kappa(G)\ge\alpha(G)$ is Hamiltonian.
In 1990, Jackson and Ordaz~\cite{JO} conjectured that
$\kappa(G)>\alpha(G)$ implies pancyclicity.
Following substantial progress in~\cite{KS,DCSP},
Letzter~\cite{Letzter} recently settled this conjecture
for sufficiently large graphs.

Another conjecture of Erd\H{o}s from 1972 asks whether
every Hamiltonian graph with independence number at most
$k$ and at least $\Omega(k^2)$ vertices is pancyclic.
This conjecture was recently resolved by Dragani\'{c},
Munh\'{a} Correia and Sudakov~\cite{DCS}, who proved that
$(2+o(1))k^2$ vertices suffice, a bound that is asymptotically
best possible.
For further results in the spirit of Bondy's meta-conjecture~\cite{BondyMeta},
we refer the reader to~\cite{SH74,SH88,BS90}.

Pancyclicity specifies every cycle length, but one can also ask
how many distinct lengths a graph must contain.
For a graph $G$, let $\LL(G)$ be the set of its cycle lengths,
known as its \emph{cycle spectrum}.
The study of this set connects degree conditions to extremal
problems about cycles, even without a Hamiltonicity assumption.
For example, Sudakov and Verstra\"{e}te~\cite{SV} proved in 2008
that a graph of average degree $d$ and girth $g$ (the length
of a shortest cycle) has
$\Omega(d^{\lfloor(g-1)/2\rfloor})$ consecutive even cycle lengths
for sufficiently large $d$.
Gao, Huo, Liu and Ma~\cite{GHLM} obtained sharp degree conditions
for cycles of consecutive lengths and for cycle lengths in
prescribed residue classes.
In a related direction, Liu and Montgomery~\cite{LM} solved the
Erd\H{o}s--Hajnal odd cycle problem by showing, among other
results, that the sum of the reciprocals of the odd cycle lengths
must grow with the chromatic number.
These results illustrate how degree conditions and chromatic
number of a graph influence the number and distribution
of its cycle lengths.

We study the lengths of cycles through a prescribed edge of a
longest cycle. We begin with Hamiltonian graphs.
Without Hamiltonicity, even connected graphs of minimum
degree three may have only two distinct cycle lengths:
take disjoint copies of $K_4$ and join them in a chain
by bridges.
On the other hand, even Hamiltonian graphs with arbitrarily
large minimum degree need not be pancyclic, as complete
bipartite graphs with equal parts show.
Nevertheless, one may ask whether Hamiltonicity together
with minimum degree at least three guarantees a positive
proportion of the possible cycle lengths.
In 1999, Jacobson and Lehel raised this question for regular
graphs at the conference \emph{Paul Erd\H{o}s and His Mathematics};
see~\cite{M,BGS}.
They conjectured that for each $k\ge3$, every $k$-regular
Hamiltonian graph on $n$ vertices has $\Omega(n)$ distinct
cycle lengths.
For fixed $k\ge3$, Gould, Jacobson and Pfender obtained a lower
bound of order $\sqrt n$ in the regular Hamiltonian case
(see~\cite{M,BGS}).
In 2016, Verstra\"{e}te~\cite[Conjecture XII]{V} proposed a stronger conjecture,
asserting that every graph of minimum degree at least three
with a longest cycle of length $t$ has $\Omega(t)$ distinct
cycle lengths.
Its Hamiltonian case, also stated by Gir\~{a}o, Kittipassorn
and Narayanan~\cite[Conjecture 4.2]{GKN} and by Buci\'{c},
Gishboliner and Sudakov~\cite[Conjecture 1.1]{BGS}, is the
following. 
Write $\delta(G)$ for the minimum degree of $G$.

\begin{conjecture}[\cite{V},\cite{GKN},\cite{BGS}]\label{cvgb}
Every $n$-vertex
Hamiltonian graph $G$  with $\delta(G)\ge 3$ has $\Omega(n)$ distinct cycle lengths.
\end{conjecture}

Given a Hamilton cycle $C$ in a graph $G$, an edge outside
$C$ is called a chord of $C$.
The minimum degree condition in Conjecture~\ref{cvgb}
cannot simply be replaced by an average degree condition.
In 2012, Milans, Pfender, Rautenbach, Regen and West~\cite{M}
showed that every $n$-vertex Hamiltonian graph of average
degree at least three has $\Omega(\sqrt n)$ distinct cycle
lengths, and that this bound is best possible up to a constant
factor.
Thus even $\Omega(n)$ chords of a Hamilton cycle do not
necessarily guarantee $\Omega(n)$ distinct cycle lengths.
The distribution of the chords is therefore crucial.

The main advance towards the conjecture above was made by
Buci\'{c}, Gishboliner and Sudakov~\cite{BGS}
in 2022.
They proved that an $n$-vertex Hamiltonian graph of minimum
degree at least three has at least $n^{1-o(1)}$ distinct
cycle lengths.
As intermediate steps towards the linear bound, they proposed
the following conjecture on the distribution of cycle lengths.

\begin{conjecture}
    [{\cite[Conjecture 5.1]{BGS}}]\label{cbgs}
Every $n$-vertex Hamiltonian graph of minimum degree at least three
contains:
    (1) $\Omega(\sqrt n)$ distinct cycle lengths in an interval
    of length $O(\sqrt n)$;
    (2) $\Omega(\sqrt n)$ distinct cycle lengths whose pairwise
    distances are at least $c\sqrt n$ for some absolute constant
    $c>0$.

\end{conjecture}

By the pigeonhole principle and a greedy argument,
Conjecture~\ref{cvgb} implies both parts of
Conjecture~\ref{cbgs}.
In this paper, our first result establishes Conjecture~\ref{cvgb} in a
stronger form: all the cycles can be chosen to contain
any prescribed edge of a Hamilton cycle.
Let $\LL_e(G)$ denote the set of lengths of cycles containing
an edge $e$ of $G$.
The length of a path or cycle is its number of edges.

\begin{theorem}\label{main}
There is an absolute constant $\alpha>0$ such that for every
Hamiltonian graph $G$, every Hamilton cycle $C$ of $G$
and every $e\in E(C)$, we have $|\LL_e(G)|\ge 1+\alpha K$,
where $K$ is the number of vertices of $G$ of degree
at least three.
\end{theorem}

Taking $K=n$ proves Conjecture~\ref{cvgb}. Even for a prescribed
edge, partitioning $[1,n]$ into intervals of size $\lceil\sqrt n\rceil$,
with a possibly shorter last interval,
gives the first part of Conjecture~\ref{cbgs}. For the second, repeatedly
select the smallest remaining length $\ell$ and discard all lengths in
$[\ell,\ell+\lceil\sqrt n\rceil)$.

We next extend the prescribed edge to a long path along the Hamilton cycle.

\begin{theorem}\label{commonpath}
For any fixed $0<\varepsilon<1/2$, every Hamilton cycle $C$
in an $n$-vertex graph of minimum degree at least three contains
a path $P$ through any prescribed edge of $C$ such that $P$ has
length at least $(1/2-\varepsilon)n$ and is contained in cycles
of $\Omega_\varepsilon(n)$ distinct lengths.
Moreover, the coefficient $1/2$ is asymptotically best possible.
\end{theorem}

We now return to Verstra\"{e}te's Conjecture XII.
Write $c(G)$ for the circumference of $G$, the length of a longest cycle.
For $2$-connected graphs of minimum degree at least three, the
prescribed-edge conclusion extends to every longest cycle whenever
$c(G)$ is at least a fixed positive fraction of the order of $G$.

\begin{theorem}\label{thm:longest-cycle-linear}
For every real $0<\varepsilon\le 1$, there exists a
constant $c_\varepsilon>0$ such that the following holds.
Let $G$ be a $2$-connected $n$-vertex graph with
$\delta(G)\ge 3$ and $c(G)\ge\varepsilon n$.
For every longest cycle $C$ of $G$ and every
$e\in E(C)$, we have
\[
   |\LL_e(G)|\ge c_\varepsilon c(G).
\]
\end{theorem}
The next theorem disproves Conjecture XII even for $2$-connected
cubic graphs. A uniform linear bound in terms of $c(G)$ can fail
even when $|V(G)|/c(G)$ is allowed to grow arbitrarily slowly.

\begin{theorem}\label{thm:longest-cycle-sharp}
For every function $f:\mathbb{N}\to\mathbb{R}$ with
$f(t)\to\infty$ as $t\to\infty$, there exists a
sequence of $2$-connected cubic graphs $G_i$ with
$t_i=c(G_i)\to\infty$ such that
$|V(G_i)|\le t_i f(t_i)$ and
$|\LL(G_i)|/t_i\to0$.
\end{theorem}

We first outline the proofs of Theorems~\ref{main} and~\ref{commonpath}.
To prove Theorem~\ref{main}, we delete the prescribed edge of
the Hamilton cycle and seek paths of many distinct lengths
between its endpoints.
We split the resulting Hamilton path into two parts with
nearly equal numbers of chord endpoints.
If few vertices are incident with chords between the two parts,
we use induction and a sumset estimate to combine the path
lengths obtained in the two parts.
Otherwise, we study paths that alternate between the two parts
by using chords.
The key observation is that, for chords in a suitable order,
adding two more chords changes the length of such a path
by the difference of the lengths of two paths using one chord
each, plus two.
We construct two families of smaller graphs such that
their path lengths can be added independently.
If there are too few distinct path lengths, a small sumset
theorem places one of the resulting sets of sums in a
generalized arithmetic progression.
The length identity then allows us to bound the number
of selected chords in terms of the number of distinct path
lengths, yielding the desired linear bound.

To prove Theorem~\ref{commonpath}, we extend the prescribed edge
in two opposite directions along the Hamilton cycle.
Deleting the internal vertices of each extension leaves
a Hamilton path in the remaining graph.
Since the two sets of deleted vertices are disjoint,
every chord incident with a vertex outside both sets
survives in at least one of the two graphs.
Consequently, at least one of the remaining Hamilton paths
has linearly many vertices incident with chords.
Applying our path length result to this graph yields cycles
of linearly many distinct lengths containing the corresponding
extension.

For Theorem~\ref{thm:longest-cycle-linear}, fix a longest cycle $C$
and an edge $e$ of $C$. We find shortcuts of a common bounded length
whose ends cover a positive proportion of $C$ and whose interiors
are disjoint whenever the four ends are distinct. We treat these
shortcuts as weighted chords of $C-e$. Requiring the chords on each
path to form a matching lets us expand them without repeating vertices.
Adding $e$ closes each path into a cycle.
For Theorem~\ref{thm:longest-cycle-sharp}, we join copies of a graph
with two designated vertices in a ring. There are only two possible
path lengths between the designated vertices, and every cycle leaving
a copy traverses the whole ring.

The rest of the paper is organized as follows.
Section~\ref{cut} reduces the proof of Theorem~\ref{main}
to a problem about two disjoint paths joined by edges.
Sections~\ref{rails} and~\ref{box} solve this problem by
constructing families of smaller graphs and counting the
joining edges using additive combinatorics, respectively.
Section~\ref{segment} proves Theorem~\ref{commonpath}
and establishes sharpness. Finally, Section~\ref{sec:longest-cycles} proves
Theorems~\ref{thm:longest-cycle-linear}
and~\ref{thm:longest-cycle-sharp}.

\section{Cutting a Hamilton path}\label{cut}

We use a single path estimate for Hamilton cycles and for longest
cycles. Let $Q$ be a Hamilton path with endpoints $u,v$ in a graph.
Call the edges outside $Q$ \emph{chords} and their endvertices
\emph{active}. A path is \emph{admissible} if the chords it uses
form a matching. This restriction will let us replace chords by
paths outside a longest cycle in Section~\ref{sec:longest-cycles}.

Give the edges of $Q$ positive integer weights and every chord the
same positive integer weight $s$. The weight of a path is the sum
of its edge weights. The \emph{span} of a chord is the weight of the
subpath of $Q$ between its ends. Write $A(Q)$ for the set of weights
of admissible $uv$-paths in this graph.

\begin{lemma}\label{path}
There is an absolute constant $\alpha>0$ such that if all chords
have span greater than $s$ and $K$ vertices are active, then
\[
                     |A(Q)|\ge 1+\alpha K/s^2.
\]
\end{lemma}

When $s=1$ the span condition is automatic by simplicity.
Apply Lemma~\ref{path} to $Q=C-e$ in $G-e$ with all weights one.
The active vertices are exactly the vertices of degree at least
three in $G$. Adding $e$ to each admissible path gives cycles
through $e$ and increases every length by one. This proves
Theorem~\ref{main} once the lemma is established.

We may subdivide each edge of $Q$ of weight $a$ into $a$ unit
edges. Its new internal vertices have degree two, so a path between
the original ends using one of them traverses the entire replacement.
This preserves spans, active vertices and the admissibility of paths.
We may therefore assume that $Q$ has unit edges.

\subsection{Edges across a cut}

\begin{lemma}\label{two}
There is an absolute $0<b\le1$ with the following property.
Let $X,Y$ be vertex-disjoint paths, possibly single vertices,
with positive integer edge weights. Let $F$ consist of $m\ge1$
unit edges joining them with distinct ends on $X$.
For any ends $x$ of $X$ and $y$ of $Y$, there are $xy$-paths $P$
in $X\cup Y\cup F$ of at least $bm$ distinct weights for which
$E(P)\cap F$ is a matching.
\end{lemma}

We prove this lemma in Sections~\ref{rails} and~\ref{box}.
As above, subdivision of the two paths reduces it to the unit case.

\begin{corollary}\label{scaled}
If the edges of $F$ instead have common weight $s$, the conclusion
holds with $bm/s^2$ in place of $bm$.
\end{corollary}
\begin{proof}
Measure coordinates on each path by weight from its specified end.
Retain at least $m/s^2$ joining edges whose two coordinates have
fixed residues modulo $s$ on their respective paths. On each side
keep the distinct retained endvertices in order, joining consecutive
ones by an edge of weight their coordinate difference divided by $s$.
Use the first retained vertex on each side as the new specified end.
The joining edges now receive weight one. Lemma~\ref{two} applies,
even when one list has only one vertex. Expand the consecutive
segments and prepend and append the two fixed prefixes. Their
interiors meet none of the retained intervals, and the interiors
of the expanded segments are pairwise disjoint and contain no
retained vertex. Thus simplicity and the matching are preserved.
The resulting weights are $sw+c$ for the compressed weights $w$
and a fixed $c$, proving the assertion.
\end{proof}

\subsection{Weights in an arithmetic progression}

We control the number of active vertices by grouping consecutive
vertices of the path into blocks. The common difference of the
progression determines the block size.

\begin{lemma}\label{span}
Under the hypotheses of Lemma~\ref{path}, if
$A(Q)\subseteq\{a,a+d,\ldots,a+Dd\}$ for integers $d\ge1$ and
$D\ge0$, then $K\le200s^2D$.
\end{lemma}
\begin{proof}
We may assume $K>0$. After subdivision write $Q=v_0\cdots v_N$
with unit edges. Identify a chord $v_i v_j$, $i<j$, with the
closed interval $I=[i,j]$ of span $\ell(I)=j-i$. Comparing $Q$
with the admissible path using just this chord gives
\[
             \ell(I)\equiv s\pmod d,\qquad \ell(I)\ge s+d.
\]
For any family $\mathcal I$ of pairwise disjoint closed intervals,
the corresponding chords form a matching and can be used in order
along $Q$. The resulting weight and $N$ both lie in the progression.
Their difference in absolute value is therefore
\[
              \sum_{I\in\mathcal I}(\ell(I)-s)\le dD.
\]
In particular, $|\mathcal I|\le D$ and
$\sum_{I\in\mathcal I}\ell(I)\le(d+s)D$.

Choose an inclusion-minimal subfamily $\mathcal J$ covering the
union of all the chord intervals. When these intervals are ordered
by their left ends, both ends increase strictly, since none contains
another. If the first and third of three successive intervals met,
their union would cover the middle one. Thus the odd and even
intervals separately are disjoint, including their ends. Applying
the preceding bounds to these two families gives
\begin{equation}\label{blockcover}
      |\mathcal J|\le 2D,\qquad
      \sum_{I\in\mathcal J}\ell(I)\le 2(d+s)D.
\end{equation}
For $d\le2s$ we can count all integer points in the cover, obtaining
\[
 K\le\sum_{I\in\mathcal J}(\ell(I)+1)
   \le 2(d+s+1)D\le 8sD.
\]

Suppose now that $d>2s$. Two chords cross strictly if their four
distinct ends alternate along $Q$. Three pairwise strictly crossing
chords would have ends $x_1<x_2<x_3<y_1<y_2<y_3$, with chords
$v_{x_i}v_{y_i}$. For $i<j$, follow $Q$ to $v_{x_i}$, take its
chord to $v_{y_i}$, go backwards to $v_{x_j}$, take the chord to
$v_{y_j}$ and continue to $v_N$. The three portions of $Q$ are
vertex-disjoint and the two chords form a matching. Putting
$p_i=x_i+y_i$, we obtain a weight $L_{ij}=N-(p_j-p_i)+2s$ in
$A(Q)$. Hence
\[
                L_{12}+L_{23}-L_{13}-N=2s.
\]
The left side is divisible by $d$, a contradiction.

Partition $Q$ into consecutive blocks of $B=\lceil d/2\rceil$
vertices, with a possibly shorter last block. Call a block active
if it contains an active vertex, and let $h$ count the active blocks.
An interval $I$ meets at most $2+\ell(I)/B$ blocks, since all blocks
except possibly the first and last that it meets have $B$ vertices
strictly inside $I$. Every active vertex lies in the cover, so
by~\eqref{blockcover},
\[
 h\le 2|\mathcal J|+\frac1B\sum_{I\in\mathcal J}\ell(I)
 \le 4D+\frac{4(d+s)}dD\le 10D.
\]

No chord lies within one block, since its span is at least $s+d$.
For a fixed pair of blocks, any two spans of chords joining them
differ by at most $2(B-1)<d$. They are congruent modulo $d$ and
hence equal. Distinct chords of that span have distinct left ends,
and their right ends occur in the same order. As all left ends
precede all right ends, three such chords would cross pairwise.
Thus each pair of blocks supports at most two chords.

Place the $h$ active blocks in order on a circle and draw one
straight edge for each pair supporting a chord. Three pairwise
crossing edges would involve six distinct blocks. Choosing one
chord for each edge would preserve the alternating order of their
ends, giving three pairwise strictly crossing chords of $Q$.
By the theorem of Capoyleas and Pach~\cite{CP} with $k=2$, the
number of edges is at most $4h-10$ for $h\ge5$, and at most $4h$
for all $h$ by direct counting for $h<5$. Counting at most two
chords per edge and two ends per chord yields
\[
                    K\le 2\cdot 2\cdot 4h\le160D.
\]
Together with the bound for $d\le2s$ this proves the lemma.
\end{proof}

\subsection{Combining the two sides}

For nonempty finite integer sets we use $|F+Z|\ge |F|+|Z|-1$, obtained by first fixing the least element of $Z$ and then the greatest element of $F$. Here we write $F+Z=\{f+z:f\in F,\ z\in Z\}$.
We use the following two-set form of the $3k-4$ estimate.

\begin{lemma}\label{add}
Let $2\le p=|F|\le q=|Z|$ and put $\beta=|F+Z|-q$.
If $\beta\le2p-4$, then $F$ is contained in an arithmetic
progression of at most $\beta+1$ terms.
\end{lemma}
\begin{proof}
Translate each set to have minimum zero and divide both by the
gcd of their union. Write $F_0,Z_0$ for the resulting sets.
If the larger maximum is at least $p+q-2$, Freiman's inequality
as stated in~\cite[Theorem 2(b)]{Stanchescu} gives
$|F+Z|\ge p+q-3+p$, a contradiction. Thus both maxima are
at most $p+q-3$, even when they coincide. By
Stanchescu's theorem~\cite[Theorem 4]{Stanchescu},
\[
 |F+Z|\ge p+q-1+\max\{\max F_0-p+1,\max Z_0-q+1\}
          \ge q+\max F_0.
\]
Undoing the normalization proves the claim.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{path} assuming Lemma~\ref{two}]
Set $\alpha=b/1000$ and $\gamma=\alpha/s^2$. Fix $s$ and take
a counterexample with the fewest active vertices $K$. If $K=0$
the path itself suffices. Otherwise a single chord strictly shortens
it. Thus $K>1/\gamma\ge1000s^2$ and
$|A(Q)|<1+\gamma K<2\gamma K$.

Cut a unit edge between the $\lfloor K/2\rfloor$th active vertex
and the next one. Let $R$ count all vertices incident with a chord
across this cut. On a side with at least $R/2$ of these vertices,
choose one crossing chord at each. The original ends are ends of
the two separate paths, so every admissible path given by
Corollary~\ref{scaled} contributes to $A(Q)$. Hence
\[
             bR/(2s^2)\le |A(Q)|<2\gamma K,\qquad R<K/250,
\]
also trivially for $R=0$.

Keep only internal chords on each side. Write $F,Z$ for the two
admissible endpoint weight sets, ordered so that $p=|F|\le q=|Z|$,
and $k_F,k_Z$ for their respective active counts. Only vertices
counted by $R$ can lose activity, so
\[
 k_F+k_Z\ge K-R,\qquad K/3\le k_F,k_Z\le\lceil K/2\rceil<K,
\]
where the lower bound follows from $\lfloor K/2\rfloor-R>K/3$.
Spans of the retained chords are unchanged. Minimality gives
$p-1\ge\gamma k_F$ and $q-1\ge\gamma k_Z$.
The sides are vertex-disjoint, so their matchings combine across
the cut edge and $1+F+Z\subseteq A(Q)$. Thus
\[
 \beta=|F+Z|-q<\gamma(K-k_Z)\le K/(1000s^2)<k_F/(200s^2).
\]
If $p\le2$, the set $F$ lies in a progression of at most two terms,
contradicting Lemma~\ref{span} since $k_F>200s^2$.
If $\beta\le2p-4$, Lemmas~\ref{add} and~\ref{span} give
$k_F\le200s^2\beta$, again impossible. Hence
$\beta\ge2p-3\ge3(p-1)/2$ and
\[
 |A(Q)|-1\ge q-1+\beta
 \ge\gamma(k_Z+3k_F/2)
 \ge\gamma(K-R+k_F/2)>\gamma K.
\]
This contradiction proves the lemma.
\end{proof}

\section{Two paths joined by edges}\label{rails}
We prove Lemma~\ref{two} in the unit case, which suffices by subdivision. Buci\'{c}, Gishboliner and Sudakov~\cite[Section 3]{BGS} studied paths between two disjoint paths to construct cycles of different lengths. Following their method, draw the paths as two rails with the chosen ends at the top. Call the joining edges rungs. We use only these edges and the rails. Call a path admissible if its rungs form a matching. Write $T$ for the lengths of admissible paths joining the two tops. In every smaller graph the same convention applies with its own chosen tops. Number the vertices of each rail from zero at the top. A rung at $(x_i,y_i)$ yields length $a_i=x_i+y_i+1$ by using just that rung. Order rungs by increasing $x_i$. The $y_i$ may repeat.

A section consists of a subpath of each rail and some rungs between them. We may choose either end of each subpath as its top when applying Lemma~\ref{two} locally. Sections disjoint on both rails are \emph{parallel} if they occur in the same order and \emph{in reverse order} if one list reverses the other. For parallel sections the one-rung lengths are disjoint across sections, since both coordinates increase.

We use the same selection rule to find zigzags of widely different lengths and to connect paths in parallel sections. The idea of varying a path length by two also appears in the work of Liu and Montgomery~\cite{LM} on the Erd\H{o}s--Hajnal odd cycle problem. In our setting the increment of two is combined with the one-rung lengths, rather than used to prescribe a particular path length.

\begin{lemma}\label{select}
Choose either $\le$ or $\ge$ to compare $Y$-coordinates in list order. From the list of $m$ rungs one can retain disjoint groups of consecutive rungs and some individual rungs, called singles, with the following properties.
\begin{itemize}
\item Each group has at least two rungs. Its first and last $Y$-coordinates satisfy the chosen comparison.
\item Across any two groups or singles, all $Y$-coordinates satisfy the opposite strict comparison in list order (respectively $>$ or $<$).
\item If the group sizes are $l_i$ and there are $z$ singles, then $m\le z+3\sum_i l_i$.
\end{itemize}
\end{lemma}
\begin{proof}
If no pair qualifies, keep all entries as singles. Otherwise choose a qualifying pair with largest index gap $l-1$ and retain the $l$ entries between them, including both ends. On each side discard the nearest $l-1$ entries, or all if fewer remain. Entries in distinct parts of the remaining list (left, group, right) differ in index by at least $l$, so they cannot satisfy the comparison. Recurse on the left and right separately. Each group accounts for at most $l+2(l-1)<3l$ entries.
\end{proof}

Take an odd subsequence of rungs with strictly decreasing $Y$-coordinates. Starting at the top of $X$, cross the rungs in order, going up $Y$ from the first to the second, down $X$ from the second to the third, and so on. Finish at the top of $Y$. The strict orders ensure that the intervals used on each rail are disjoint and all rung ends on either rail are distinct. In particular every such path, including each odd prefix completed to the tops, is admissible. We call this path a zigzag. Appending two later rungs $i,j$ in the same order changes its length from $u$ to
\begin{equation}\label{zig}
 u'=u-a_i+a_j+2.
\end{equation}
Indeed, if the old last rung meets $Y$ at coordinate $y$, the final part of length $y$ is replaced by parts of lengths $y-y_i$, $x_j-x_i$ and $y_j$, together with two rungs. The change is therefore $(x_j-x_i)+(y_j-y_i)+2$, which equals $-a_i+a_j+2$. Hence $|T|\ge2$ whenever $m\ge3$. If all $a_i$ agree, the $y_i$ strictly decrease and a three-rung zigzag is two edges longer than a one-rung path.

\begin{lemma}\label{diam}
For $m\ge12$ the lengths of zigzags have diameter at least $m/24$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{select} with $\le$. By~\eqref{zig}, a zigzag has length equal to the alternating sum of its one-rung lengths, starting with a plus sign, plus the number of rungs minus one.

If $z<m/2$, the groups have total size at least $m/6$. Keep an odd number of groups, dropping a smallest one if necessary. At least $m/12$ rungs remain in them. Choose the first or last rung of each group. The chosen rungs are in strict reverse order across groups by Lemma~\ref{select}, so every choice is a zigzag. In a group of size $l$ the two lengths differ by at least $l-1\ge l/2$, since the last $Y$-coordinate is at least the first and the $X$-coordinate increases by at least $l-1$. Maximizing and minimizing each signed term independently yields diameter at least $m/24$.

If $z\ge m/2$, form $\lfloor z/3\rfloor$ consecutive triples of singles. Keep an odd number of triples by dropping the last if necessary. Since $z\ge m/2\ge6$, we have $\lfloor z/3\rfloor\ge z/6$. Thus at least $\lfloor z/3\rfloor/2\ge m/24$ triples remain. Choose one rung or all three in each. Either choice fixes the same starting sign for the next triple. If two one-rung lengths differ, we may choose between them. If all three equal $a$, using three instead of one leaves the signed sum $\pm a$ unchanged and increases the length by two. Thus every triple contributes at least one to the diameter: the maximizing and minimizing choices within a triple do not change the signs or the choices in the other triples.

\end{proof}

We next find two families of independent choices. A sum of sets consists of all sums formed by taking one element from each set.

\begin{lemma}\label{split}
There is an absolute $0<\delta<1$ with the following property. Write $N=|T|$. If $N<\delta^2m$, there are two families of smaller graphs as in Lemma~\ref{two}, each with its own choice of tops. In each family there are at most $N$ graphs. Each graph has between $3$ and $m-1$ rungs and each family has at least $\delta m$ rungs in total. If $F$ and $Z$ are the sums of the admissible length sets in the two families, then $T$ contains a translate of $F+Z$.
\end{lemma}

\begin{proof}
We show that $\delta=10^{-6}$ works. We first find three sections by the partition method used in~\cite[Lemma 4.1]{BGS} to prove a recursive lower bound on the number of lengths. Here the three sections serve a different purpose: they let us add the lengths of two families of smaller graphs without common vertices. Two supply choices and the third allows us to return to the prescribed end.

\begin{claim}[Three ordered sections]
There are three parallel or reverse-order sections, each with $h=\lceil m/10000\rceil$ rungs.
\end{claim}
\begin{proof}
All rungs at a fixed vertex of $Y$ have different one-rung lengths, so there are at most $N$ of them. Thus each vertex of $Y$ meets fewer than $m/40$ rungs because $N<\delta^2m$. Each vertex of $X$ meets at most one. On each rail take shortest successive blocks meeting at least $m/40$ rungs, and a possible remainder. Each complete block contains endpoints of at least $m/40$ rungs. Since a vertex meets fewer than $m/40$ rungs, stopping at the first vertex at which the count reaches $m/40$ ensures that the block meets at most $m/20$ rungs. Thus there are at most 41 blocks per rail, including the remainder. Select a block pair carrying the most rungs and remove both blocks, five times. Before each choice at least $3m/5$ rungs remain, since each deletion loses at most $m/10$. Thus some pair has at least $3m/(5\cdot41^2)>m/10000$ rungs. Among five pairs ordered on $X$, three are monotone on $Y$ by the Erd\H{o}s--Szekeres theorem~\cite{ES}. Retain $h$ rungs in each. Since $h>N\ge1$ and $m>\delta^{-2}$, each section meets at least two vertices on each rail and $3\le h<m$.
\end{proof}

Number the sections along $X$. In reverse order, each of the first two sections forms a family by itself. Reverse both rails of the second section. Travel from the top of $X$ through the first section between its tops, then up $Y$ to the second section and through it between its original bottoms. Continue down $X$ to a fixed rung of the third and return up $Y$. The connecting intervals meet the chosen paths only at their ends and have fixed total length. The two local matchings and the fixed rung have disjoint endvertex sets because the sections are vertex-disjoint on both rails. The connectors add no rungs. This proves the assertion in this case.

For parallel sections we need two disjoint paths in each of the first two sections, joining the two tops to the two bottoms in either pairing. We require the rungs used by the two paths together to be a matching. Call such a pair a linkage and count its total length.

\begin{claim}[Independent choices in parallel sections]
In each of the first two parallel sections there is a family as in the lemma whose sum, up to translation, consists of linkage lengths.
\end{claim}
\begin{proof}
Apply Lemma~\ref{select} with $\ge$ inside the section. The intervals spanned by the groups on the two rails are parallel. In a group of size $l$, let $y_1\ge y_l$ be the first and last $Y$-coordinates. Assign each interior rung to the first applicable class below.
\[
 y<y_1,\qquad y>y_l,\qquad y=y_1=y_l .
\]
These classes cover all interior rungs: a coordinate that satisfies neither strict inequality must satisfy $y_1\le y\le y_l$, hence $y=y_1=y_l$. A rung in the first class lies strictly above the first rung on $Y$. A rung in the second class lies strictly below the last rung on $Y$. Take the larger of these two classes if it has at least three rungs, and otherwise take none.

Let $a$ count the rungs taken in this group and let $p$ count the distinct one-rung lengths of the entire group, measured from the parent tops. If $a>0$, each of the first two classes has at most $a$ rungs; otherwise each has at most two. Thus their combined size is at most $2a+4$. The third contains at most $p$, since all its rungs meet the same vertex of $Y$. Including the two end rungs, $l\le2a+6+p\le2a+7p$. The groups and singles occur in the same order on both rails, so their one-rung lengths are disjoint. Thus $z+\sum p\le N$ and
\[
 h\le z+3\sum l\le21N+6\sum a.
\]
The selected classes therefore contain at least $(h-21N)/6\ge\delta m$ rungs in total. Each nonempty class with its two spanning intervals forms a smaller graph. There are at most $N$ such graphs.

For a group contributing a smaller graph, let its two rail intervals be the
hulls of all rungs in the group. Suppose the first class was selected.
Use the first rung as an anchor, as in Figure~\ref{link}. Its $X$-end
is the group top on $X$. Cross this rung and continue to the group
bottom on $Y$. The selected rungs lie strictly below the anchor on
$X$ and strictly above it on $Y$. In their own two hulls choose any
admissible path from the top on $Y$ to the bottom on $X$. Extend
these ends to the group top on $Y$ and bottom on $X$, respectively.
The extensions are exterior to the selected hulls except at their
attachment points, even if the selected $Y$-hull is a single vertex.
The extended path is disjoint from the anchor path, and its matching
avoids both ends of the anchor. For the second class reverse both
orders and use the last rung, then reverse the two paths back.
In both cases the anchor path and extensions have fixed total length.

Join successive contributing groups along both rails, traversing
unused portions without taking any rungs. At each step the two paths
induce a bijection from the two incoming ends to the two outgoing
ends. Composing these bijections yields two disjoint paths for every
combination of choices. All connecting lengths are fixed, and
different groups have disjoint hulls on both rails, so their combined
rungs still form a matching.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=0.88cm,thick,font=\small]
\definecolor{sea}{HTML}{006961}
\definecolor{rust}{HTML}{A7471C}
\draw[gray!65,densely dotted] (0,0)--(0,3.35) (5,0)--(5,3.35);
\draw[gray!75,thin] (0,1.5)--(5,2.94) (0,1.1)--(5,2.33) (0,.45)--(5,2.74);
\draw[rust,very thick] (0,3.35)--(0,2.10)--(5,.8)--(5,0);
\draw[sea,very thick] (5,3.35)--(5,2.94)--(5,2.74)--(0,.45)--(0,0);
\foreach \x/\y in {0/1.5,0/1.1,0/.45,0/2.10,5/2.94,5/2.74,5/2.33,5/.8}
 \fill (\x,\y) circle (1.7pt);
\node[above] at (0,3.35) {$X$};
\node[above] at (5,3.35) {$Y$};
\node[left,rust] at (0,2.10) {first rung};
\draw[sea] (-.18,.45)--(-.3,.45)--(-.3,1.5)--(-.18,1.5);
\draw[sea] (5.18,2.33)--(5.3,2.33)--(5.3,2.94)--(5.18,2.94);
\end{tikzpicture}
\caption{The brown path uses the first rung. Inside the bracketed intervals the green path can use any admissible route from the top on $Y$ to the bottom on $X$. Crossings in the drawing are not vertices.}\label{link}
\end{figure}
Join the two linkages along both rails. Extend upwards to the parent tops and downwards to a fixed rung of the third section. This rung joins the two disjoint paths into one regardless of the pairings. The closing rung has both ends outside the two linkages, so it preserves the matching. All added lengths are fixed, proving Lemma~\ref{split}.
\end{proof}

\section{Counting rungs in a progression}\label{box}
In Lemma~\ref{split}, induction will force $F$ and $Z$ to be large compared with $T$. Since $|F+Z|\le|T|$, a small sumset theorem places $F$ in a short progression. We count the rungs of each smaller graph in its own interval of this progression.

We use the small sumset theorems of Green and Ruzsa~\cite{GR} and Tao and Vu~\cite{TV}. Their purpose here is to express path lengths as integer coordinate vectors, so that equal sums of lengths also have equal sums of vectors.

An integer box is a product $D=\prod_{j=1}^r\{0,\ldots,L_j\}$. A generalized arithmetic progression is a set $P=c+\lambda(D)$, where $c$ is an integer and $\lambda(v)=\sum_j d_j v_j$ has integer coefficients. We require $\lambda$ to be injective on the box $4D$ with side bounds $4L_j$. Thus $|P|=|D|$ and every $a\in P$ has a unique coordinate vector $v(a)\in D$. If two sums of four elements of $P$ agree, their sums of coordinate vectors agree as well. Indeed both vectors lie in $4D$ and the terms $4c$ cancel.

\begin{lemma}\label{contain}
For each fixed $0<\rho\le1$ there exists $C_\rho$ with the following property. If $N>0$, $|F|,|Z|\ge\rho N$ and $|F+Z|\le N$ for finite integer sets, then $F\subseteq c+\lambda(D)$ as above with $|D|\le C_\rho N$.
\end{lemma}
\begin{proof}
Petridis's form of Pl\"{u}nnecke's inequality~\cite[Theorem 3.1]{P} supplies a nonempty $Z'\subseteq Z$ with
$|Z'+F+F|\le |Z'|(|Z+F|/|Z|)^2$.
Translating $F+F$ by any element of $Z'$ yields a subset of $Z'+F+F$. Hence $|F+F|\le |Z'+F+F|\le N^2/|Z|\le\rho^{-2}|F|$. By Green and Ruzsa~\cite[Theorem 1.1]{GR}, $F$ is contained in a translate of the image of an integer box of dimension bounded in terms of $\rho$ and size at most a constant depending on $\rho$ times $|F|$. The only finite subgroup of the integers is trivial.

Denote this box by $D$. The difference box $D-D$ contains $D$ since $0\in D$. It is symmetric and has size $\prod_{j=1}^r(2L_j+1)\le2^r|D|$ in dimension $r$. Apply the containing progression theorem of Tao and Vu~\cite[Theorem 1.9]{TV} in the torsion-free group of integers with dilation factor four. The containing progression has size at most a factor depending on the dimension times the size of the symmetric progression, and its map is injective on the fourfold dilation. Round its bounds down to integers and translate to start at zero. Translation preserves injectivity on the dilated box. Since $|F|\le N$, the assertion follows.
\end{proof}

We count only points of the progression within the range of the path lengths. This will allow us to use intervals with disjoint interiors in one progression for different graphs.

\begin{lemma}\label{single}
For two rails with $m$ rungs as in Lemma~\ref{two}, suppose $T\subseteq P\cap I$ for an interval $I$ and a progression $P$ as above. Then $m\le48|P\cap I|$. In particular the factor 48 is independent of the dimension of $P$.
\end{lemma}
\begin{proof}
If no three rungs have strictly decreasing $Y$-coordinates in list order, each length $a_i=x_i+y_i+1$ occurs at most twice, since equal lengths force decreasing $Y$-coordinates. Then $m\le2|T|$.

Otherwise a decreasing triple yields a relation $u'+a_i-u-a_j=2$ by~\eqref{zig}. Each relation uses only admissible paths, by the strict orders in the zigzag. All such relations yield the same vector
$w=v(u')+v(a_i)-v(u)-v(a_j)$.
Indeed, equating two expressions for 2 and moving negative terms across gives equal sums of four lengths. The corresponding vector sums agree by injectivity on $4D$. Because the positive and negative terms in the relation have equal counts, applying $\lambda$ cancels the translation $c$ and gives $\lambda(w)=2$.

Group the rungs by the lines $v(a_i)+\mathbb Z w$, where $\mathbb Z w$ consists of the integer multiples of $w$. Two such lines are either equal or disjoint. Every zigzag using only rungs of one group has its length vector on that line. This is true for a one-rung path by definition. By the definition of $w$, appending two rungs changes its vector by $v(a_j)-v(a_i)+w$, which is a multiple of $w$ because both rungs belong to the group. Induction on the odd number of rungs proves the assertion.

Consider a group of $s$ rungs. The points on its line in $D$ whose images under $v\mapsto c+\lambda(v)$ lie in $I$ have consecutive integer multipliers of $w$. Indeed every coordinate bound and the condition on the image restrict the multiplier to an interval. Since $\lambda(w)=2$, the images of these consecutive points form an arithmetic progression of common difference two. If there are $f$ points, its diameter is $2(f-1)$. For $s\ge12$, Lemma~\ref{diam} applied to these rungs on the original rails yields $s/24\le2(f-1)$. For $s<12$ we have $f\ge1$. Thus $s\le48f$ in both cases. Summing over the disjoint sets proves the lemma.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{two}]
Let $\delta$ be as in Lemma~\ref{split} and take $C=C_{\delta/2}$ from Lemma~\ref{contain}. Choose $0<b<\min\{\delta^2,\delta/(48(C+1))\}$. In a counterexample with fewest rungs, $N=|T|<bm$. Take the two families of Lemma~\ref{split}. For a smaller graph with $h$ rungs its length set $A$ satisfies $|A|\ge bh$ by minimality and $|A|\ge2$ since $h\ge3$. Thus $|A|-1\ge bh/2$. Summing over either family and using $|U+V|-1\ge(|U|-1)+(|V|-1)$ yields $|F|,|Z|\ge b\delta m/2>\delta N/2$. Since $|F+Z|\le N$, Lemma~\ref{contain} places $F$ in a progression $P$ of size at most $CN$.

Write $F=A_1+\cdots+A_k$. Start with all summands at their minima and change them to their maxima one at a time. At step $i$, vary the $i$th summand over all of $A_i$, keeping the other choices fixed. The sums form a translate of $A_i$ inside $P$. Let $I_i$ be the interval from the first to the last sum at this step. Each interval ends where the next begins and has positive length because $|A_i|\ge2$. Thus their interiors are disjoint and only the $k-1$ shared endpoints can be counted twice. It follows that $\sum_i|P\cap I_i|\le |P|+k-1$.

Translating $P$ and $I_i$ back by the same amount (which changes only the constant term of the progression) allows us to apply Lemma~\ref{single} to $A_i$. Since $k\le N$, the first family has at most $48(|P|+k-1)\le48(C+1)N<\delta m$ rungs. This contradicts the lower bound of $\delta m$ in Lemma~\ref{split}, and hence proves Lemma~\ref{two}.
By the reduction in Section~\ref{cut}, this completes the proof of Lemma~\ref{path} and Theorem~\ref{main}.
\end{proof}

For completeness, we record how Theorem~\ref{main} settles
both parts of Conjecture~\ref{cbgs}. For $K=n$, there are at
least $\alpha n$ distinct cycle lengths. Partition
$\{1,\ldots,n\}$ into consecutive intervals of
$\lceil\sqrt n\rceil$ integers, with a possibly shorter last interval. There are at most
$\lceil\sqrt n\rceil$ such intervals, so one contains
at least $\alpha n/\lceil\sqrt n\rceil$ cycle lengths.
For the second part, repeatedly select the smallest remaining
cycle length and discard all remaining lengths that differ
from it by less than $\lceil\sqrt n\rceil$.
Each step removes at most $\lceil\sqrt n\rceil$ lengths,
including the selected one. Thus we obtain at least
$\alpha n/\lceil\sqrt n\rceil$ lengths with pairwise distances
at least $\lceil\sqrt n\rceil$, as required.

\section{Proof of Theorem~\ref{commonpath}}\label{segment}
We now prove Theorem~\ref{commonpath}. We first establish a more
general bound in terms of the number of vertices of degree at least
three. This bound also gives the sharpness example for
Theorem~\ref{commonpath}.

Let $G$ be an $n$-vertex Hamiltonian graph and let $H$ be a
Hamilton cycle in $G$, with vertices $v_1,\ldots,v_n$ in cyclic
order. Fix an edge $e=v_nv_1$ of $H$. For an integer
$0\le t\le\lfloor n/2\rfloor$, let $P_+$ and $P_-$ be the
paths obtained by extending $e$ by $t$ edges along $H$ at
$v_1$ and $v_n$, respectively. Both paths have length $t+1$.
For a path $P$, let $\LL_P(G)$ denote the set of lengths of
cycles containing $P$.

\begin{theorem}\label{extension}
With $K$ as in Theorem~\ref{main} and $c=\alpha/2$,
\[
 \max\{|\LL_{P_+}(G)|,|\LL_{P_-}(G)|\}\ge 1+c\max\{K-2t,0\}.
\]
For each $4\le K\le n$ and $2\le t\le\lfloor n/2\rfloor$ there is an example with the same parameters in which the maximum is at most $1+\max\{K-2t,0\}$.
\end{theorem}

\begin{proof}
If $t=0$, the lower bound follows from Theorem~\ref{main}.
If $K\le2t$, it follows because $H$ contains both extensions.
We may therefore assume $0<2t<K$.

Delete $v_1,\ldots,v_t$ from $G$, and let $k_+$ count the
active vertices of the Hamilton path $v_{t+1}\cdots v_n$
in the remaining induced graph. Every path between $v_{t+1}$
and $v_n$ in this graph meets $P_+$ only at its endpoints.
Consequently, adding $P_+$ to any such path produces a cycle
containing $P_+$ and increases its length by $t+1$.
By Lemma~\ref{path}, $|\LL_{P_+}(G)|\ge1+\alpha k_+$.
Similarly, deleting $v_{n-t+1},\ldots,v_n$ leaves a Hamilton
path $v_1\cdots v_{n-t}$. If $k_-$ is its number of active
vertices, then $|\LL_{P_-}(G)|\ge1+\alpha k_-$.

At least $K-2t$ vertices incident with chords of $H$ lie
outside both deleted sets. Each chord at such a vertex
survives in at least one of the two induced graphs, since
the deleted sets are disjoint. A surviving chord is not
an edge of the remaining Hamilton path. Thus each of these
vertices is active in at least one of the two graphs, and
$k_++k_-\ge K-2t$. Therefore
$\max\{k_+,k_-\}\ge(K-2t)/2$, proving the lower bound
with $c=\alpha/2$.

For the upper bound start with $H$. When $K\ge2t$, add $v_iv_{n-t+i}$ for $1\le i\le t$ and $v_{t-1}v_{t+j}$ for $1\le j\le K-2t$. These are chords since all index differences lie in $[2,n-2]$. They cover exactly $K$ vertices since the second family adds the vertices $v_{t+1},\ldots,v_{K-t}$ when $K>2t$.

Every chord meets the interior of $P_+$, where both cycle edges are prescribed. Hence only $H$ contains $P_+$. A cycle containing $P_-$ cannot use the first family. Its complementary path from $v_1$ to $v_{n-t}$ must reach $v_{t-1}$ along $H$. There it may continue or take one of the $K-2t$ remaining chords. If it takes a chord to $v_{t+j}$, following $H$ backwards would lead either to the already visited vertex $v_{t-1}$ or to a chord returning to that vertex. Neither can occur on a path ending at $v_{n-t}$. Hence the path must continue forwards along $H$. If it does not take a chord at $v_{t-1}$, it cannot take any chord later without returning to that vertex. In all cases the choice at $v_{t-1}$ determines the entire path, so there are at most $1+K-2t$ lengths.

For $K<2t$ use only the first family with $s=\lceil K/2\rceil$ in place of $t$. If $K$ is odd, change $v_sv_n$ to $v_sv_{n-s+2}$. Since $s\ge3$ and $n\ge2s$, this is a chord whose right end is already covered by the second chord. Only $v_n$ loses coverage. In both cases exactly $K$ vertices meet chords, all of which join the two interiors. Thus only $H$ contains either path.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{commonpath}]
Since $\delta(G)\ge3$, we have $K=n$. Take
$t=\lfloor(1/2-\varepsilon)n\rfloor$ in Theorem~\ref{extension}.
Then $n-2t\ge2\varepsilon n$ and both extensions have
length $t+1\ge(1/2-\varepsilon)n$.
Consequently, at least one of $P_+$ and $P_-$ is contained
in cycles of at least $1+\alpha\varepsilon n$ distinct
lengths, as required.

To prove sharpness, let $n\ge4$ be even and take the graph
from the proof of Theorem~\ref{extension} with $K=n$ and
$t=n/2$. Its chords are precisely the edges $v_iv_{i+n/2}$
for $1\le i\le n/2$, so every vertex has degree three.
Let $P$ be any subpath of $H$ of length greater than $n/2$.
Its internal vertices include at least $n/2$ consecutive
vertices of $H$. Any $n/2$ consecutive vertices meet every
pair of vertices joined by a chord in this graph.
Hence every chord has an endpoint in the interior of $P$.
Since both incident edges of $H$ at each internal vertex
of $P$ already belong to $P$, no cycle containing $P$ can
use any chord. The only such cycle is therefore $H$.
This proves that the coefficient $1/2$ cannot be increased,
even for cubic Hamiltonian graphs.
\end{proof}

\section{Cycle lengths through edges of a longest cycle}
\label{sec:longest-cycles}

The estimate needed here follows from the matching condition in
Lemma~\ref{path}. It suffices to control intersections of shortcuts
whose ends are all distinct.

\begin{lemma}\label{lem:equal-shortcuts}
Let $\alpha$ be as in Lemma~\ref{path}. Let $P$ be a path in a graph
and let $\mathcal Q$ be a family of paths of the same length $s\ge1$,
each with two distinct endvertices on $P$ and no internal vertex on
$P$, such that the distance between its endvertices along $P$ is
greater than $s$. Suppose that any two members having four distinct
endvertices are internally vertex-disjoint. If $M$ vertices of $P$
are endvertices of members of $\mathcal Q$, then
$P\cup\bigcup_{Q\in\mathcal Q}Q$ contains paths between the
endvertices of $P$ of at least $1+\alpha M/s^2$ distinct lengths.
\end{lemma}

\begin{proof}
Keep one member of $\mathcal Q$ for each unordered pair of ends.
This preserves the set of endvertices. Replace each retained path
by a chord of weight $s$ and give $P$ unit edges. These are genuine
chords since their spans exceed $s\ge1$. Apply Lemma~\ref{path}
with $M$ active vertices. Any two chords used by an admissible
path have four distinct ends, so their expansions have disjoint
interiors. All these interiors avoid $P$. Expanding therefore gives
a simple path whose length is the weight counted in the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:longest-cycle-linear}]
Fix $K=1/\varepsilon$, a longest cycle $C$ of length $t$, and
an edge $e\in E(C)$. Thus $n\le Kt$. For $u,v\in V(C)$,
let $d_C(u,v)$ be the shorter of the two $uv$-arc lengths on
$C$. Call a path with distinct endvertices $u,v$ on $C$,
all internal vertices outside $C$, and no edge of $C$, a
$C$-path. Since $C$ is longest, every such path has length
at most $d_C(u,v)$: otherwise it and the longer arc of $C$
would form a longer cycle. Call it a shortcut if its length
is strictly less than $d_C(u,v)$. Let $S$ be the set of
endvertices of shortcuts.

Every $u\in V(C)\setminus S$ has a neighbor outside $C$.
Indeed, it has degree at least three, and a chord incident
with $u$ would be a shortcut. Choose a component $H$ of
$G-V(C)$ adjacent to $u$. By $2$-connectivity, $H$ has
another neighbor $v$ on $C$. Choose a $uv$-path through $H$.
Its length equals $d_C(u,v)$ and is at least two. Associate
with $u$ a shorter $uv$-arc on $C$, choosing one arbitrarily
if the two arcs have equal length.

Each component $H$ can be chosen by at most three vertices.
Suppose $H$ is chosen by $u$ and has at least four distinct
neighbors on $C$. Two other neighbors $v,w$ lie on the same
half of $C$ starting at $u$ (assign an antipodal vertex
to either half). Attach $u,v,w$ as leaves to a spanning tree
of $H$, using one edge from each of them to $H$. In the
resulting tree $T$, the $uv$- and $uw$-paths are $C$-paths
and hence have lengths $d_C(u,v)$ and $d_C(u,w)$, because
$u\notin S$. The three distinct leaves satisfy the strict
triangle inequality, giving
\[
 d_C(v,w)=|d_T(u,v)-d_T(u,w)|<d_T(v,w)\le d_C(v,w),
\]
a contradiction (tree distances are denoted by $d_T$).
Thus every component chosen at all has at most three
neighbors on $C$. The sum of all associated arc lengths
is at most $3\sum_H(|V(H)|+1)\le6Kt$, where the sum ranges
over the components of $G-V(C)$.

No two associated arcs have alternating endvertices. If they
did, their four distinct endvertices would have come from
different components by the preceding paragraph, so the two
chosen $C$-paths would be internally disjoint. Let the four
successive arc lengths around $C$ between the four vertices
be $a,b,c,d>0$. The sum of the two path lengths is
$\min(a+b,c+d)+\min(b+c,d+a)$. Each of the four possible
sums is greater than $\min(a+c,b+d)$: it equals one of
$a+c+2b$, $b+d+2a$, $b+d+2c$, $a+c+2d$.
Together with the longer pair of opposite arcs, the two
paths form a cycle longer than $C$, a contradiction.

Each associated arc contains a vertex of $S$ in its interior.
Otherwise take a shortest associated arc with no such vertex
and choose an internal vertex $z$ (the length is at least
two). Since $z\notin S$, it has its own associated arc.
The other endvertex of this arc must belong to the original
arc, as otherwise the endvertices alternate. The arc from
$z$ to that endvertex within the original arc has length
strictly less than $t/2$ and must be the associated shorter
arc. It is strictly contained in the original arc and has
no internal vertex of $S$, a contradiction.

Let $R=\lceil12K\rceil$. Every vertex outside $S$ at
distance greater than $R$ from $S$ on $C$ has an associated
arc of length greater than $R$. Since the total arc length
is at most $6Kt$, there are at most $t/2$ such vertices.
Each vertex of $S$ covers at most $2R+1$ vertices within
distance $R$ on $C$. Hence $|S|\ge\theta t$, where
$\theta=1/(2(2R+1))$.

Let $r=\lceil8K/\theta\rceil$ and $L=2r+2$. We may assume
$t>3L$, since the cycle $C$ alone gives the desired conclusion
for smaller $t$ if $c_\varepsilon\le1/(3L)$.
Call a vertex of $S$ exceptional if it is not an endvertex
of a shortcut of length at most $L$. From each exceptional
vertex $u$, choose a shortcut; it has length greater than $L$
and its internal vertices lie in a component $H$ of $G-V(C)$
of order at least $L$. Mark its first vertex in $H$ with
the label $u$. Distinct labels may mark the same vertex.

Every ball of radius $r$ in $H$ contains at most two labels.
Otherwise take a shortest-path tree from the center of the
ball and attach the three distinct labeled vertices of $C$
as leaves to their marked vertices in the tree. The three
leaf-to-leaf paths have length at most $2r+2=L$ and are
$C$-paths. By exceptionality and the longest-cycle property,
their lengths equal the three corresponding distances on $C$.
Because $t>3L$, one of the three consecutive arcs between
these three vertices has length greater than $L$. Its
complement has length at most $L$, since the distance
between its endvertices is at most $L$. Thus all three
vertices lie on an arc of length at most $L<t/2$. One of
their three distances on $C$ equals the sum of the other
two, contrary to the strict triangle inequality between
three leaves of the tree.

Each mark belongs to at least $r$ balls of radius $r$ in its
component: in a connected graph of order at least $r$,
the ball of radius $r$ about any vertex has at least $r$
vertices. Counting label--ball incidences over all such
components shows that there are at most $2Kt/r\le\theta t/4$
exceptional vertices. In particular, we can choose
$m\ge\theta t/2$ distinct vertices, each with a chosen
shortcut of length at most $L$.

Regard these $m$ shortcuts as indexed by their distinct
chosen initial vertices. Choose a maximal subfamily of
$p$ shortcuts with pairwise disjoint sets of internal vertices.
If $p\ge m/(10L)$, retain this subfamily.
Otherwise consider the nonempty sets of internal vertices
of its members as disjoint connected root sets. A shortcut
not selected has an internal vertex in a root set by
maximality; in particular it is not a chord. Run a
multi-source breadth-first search in $G-V(C)$ starting
from the root sets, assigning each reached vertex to the
root set of its predecessor (starting with the given
assignments on root sets). Fix one endvertex on $C$ of
the shortcut corresponding to each root set.

For every unselected shortcut starting at $u$, its first
vertex outside $C$ is at distance at most $L-2$ from some
root set along the shortcut. In each assigned class first discard
initial vertices at distance at most $2L$ on $C$ from the fixed
endvertex of the assigned root set. This costs at most $4L+1$
vertices per root set. For each remaining $u$, take the first edge
off $C$, follow predecessors until reaching the assigned root set,
and follow the selected shortcut within that set to its fixed endvertex
on $C$. The ends are distinct, and the predecessor path first meets
the root set at its last vertex. Thus this is a simple path of length
at most $1+(L-2)+(L-1)\le2L$. Paths assigned to different root sets
have disjoint interiors.
The remaining paths are shortcuts, and two paths with four
distinct endvertices must belong to different root sets.
There are at least $m-p-(4L+1)p\ge m/2$ remaining initial
vertices, since $p<m/(10L)$ and $L\ge2$.

In either case, we have at least $m/(10L)$ distinct initial
vertices of shortcuts of length at most $2L$ such that
any two with four distinct endvertices are internally
disjoint. By the pigeonhole principle we can retain a
common length $s\le2L$ with at least $M\ge m/(20L^2)$
distinct endvertices. Duplicates with the same unordered
endvertex pair may now be removed without decreasing $M$.

The path $P=C-e$ is a longest path between its endvertices
in $G-e$, for a longer one together with $e$ would yield a
longer cycle. The selected shortcuts are present in $G-e$,
have no internal vertices on $P$, and their spans on $P$
are greater than $s$, since those spans are at least their
distances on $C$. Apply Lemma~\ref{lem:equal-shortcuts}
and add back $e$ to all the resulting paths. We obtain
\[
 |\LL_e(G)|\ge 1+\frac{\alpha M}{s^2}
 \ge \frac{\alpha\theta}{160L^4}t.
\]
Taking $c_\varepsilon=\min\{1/(3L),\alpha\theta/(160L^4)\}$
completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:longest-cycle-sharp}]
We construct graphs $N_r$ with two designated vertices $a,b$,
both of degree two, and all other vertices of degree three.
Let $N_1=K_4-ab$. Given $N_r$, take two disjoint copies with
designated vertices $a_i,b_i$ for $i=1,2$, add two new vertices
$a,b$, and add $aa_1,aa_2,bb_1,bb_2$ to obtain $N_{r+1}$.

The lengths of simple $ab$-paths in $N_r$ are exactly
$2r,2r+1$, and $|V(N_r)|=6\cdot2^{r-1}-2$.
Indeed this is immediate for $r=1$, and a simple $ab$-path
in $N_{r+1}$ must pass through exactly one copy, adding
two edges. The order satisfies the recurrence
$|V(N_{r+1})|=2|V(N_r)|+2$. Also every edge of $N_r$ lies
on an $ab$-path, by induction using the same construction.
Every cycle of $N_r$ has length at most $4r+2$: for $r=1$
this is immediate, and a cycle in $N_{r+1}$ either lies in
one copy or consists of one designated-vertex path in
each copy together with the four new edges, giving the
bound $2(2r+1)+4=4(r+1)+2$.

For an integer $p\ge3$, take $p$ disjoint copies of $N_r$ and
join $b_i$ to $a_{i+1}$, with indices taken modulo $p$.
Call the resulting graph $G$. It is connected and cubic.
Every edge lies on a cycle passing through all copies,
since each edge of a copy belongs to a path between its
designated vertices. Thus there are no bridges. A connected
cubic graph without bridges has no cutvertex: if deleting
a vertex creates at least two components, one receives
exactly one of its three incident edges, making that edge
a bridge. Hence $G$ is $2$-connected.

Every cycle using one edge between different copies uses all
$p$ such edges. Indeed for each copy the cut separating it
from the rest has size two, and the cycle meets this cut in
an even number of edges. In each copy such a cycle follows
a path between its designated vertices, so its length is
$p(2r+1)+j$ for some $0\le j\le p$. Conversely all these
lengths occur by choosing the paths independently.
Other cycles lie in one copy and have length at most $4r+2$.
Since $p\ge3$, the circumference and the number of distinct
cycle lengths satisfy
\[
 t=c(G)=p(2r+2),\qquad
 |\LL(G)|\le 4r+2+p+1,
 \qquad
 \frac{|V(G)|}{t}=\frac{6\cdot2^{r-1}-2}{2r+2}.
\]
For each $r\ge3$, choose $p\ge r$ sufficiently large that
$f(p(2r+2))\ge(6\cdot2^{r-1}-2)/(2r+2)$, which is possible
since $f(t)\to\infty$. The resulting sequence satisfies
$|V(G)|\le tf(t)$, $t\to\infty$ and
$|\LL(G)|/t\le(4r+p+3)/(p(2r+2))=O(1/p+1/r)\to0$.
\end{proof}

\section*{Note}
Shortly before completing this version, we became aware of an
independent preprint by Chen, Hao and Shan~\cite{CHS}, submitted
to arXiv only a few hours after the first version of our paper
was posted on Hexagon. They also proved the Hamiltonian case of
Verstra\"{e}te's Conjecture XII and hence the conjecture of Jacobson
and Lehel.

\section*{Acknowledgments}
We thank Hong Liu for useful discussions and Lanchao Wang for
suggesting that we extend our results from Hamilton cycles to
longest cycles in non-Hamiltonian graphs.

\section*{AI Declaration}
GPT 6.2 and GPT 6.3 were used to develop the proofs of the main
theorems. Human authors checked the proofs in the first version.
Human verification of the revised and new proofs in the present
version is still in progress.

\end{document}